\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\bbN}{\mathbb N}
\newcommand{\fr}{\mathbb F_2}

\newcommand{\leqb}{\mathrel{\leq_{\mathrm B}}}

\hypersetup{pdftitle={Outer automorphisms and the isomorphism problem for oligomorphic groups},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\usepackage{needspace}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Outer automorphisms and the\\ isomorphism problem for oligomorphic groups\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 12 December 2026
\end{center}
\noindent\textbf{Abstract.}
The outer automorphism groups of closed oligomorphic permutation groups are exactly the totally disconnected locally compact second countable groups. For automorphism groups of countably infinite $\omega$-categorical structures in finite languages they are exactly the countable discrete groups, already for simple graphs. Topological isomorphism of oligomorphic groups is Borel bireducible with the universal countable Borel equivalence relation. The lower bound holds with any one admissible outer group prescribed, even the trivial group, and with all the groups centerless and $G$-finite. The construction encodes a connected colored graph in the lattice of finite supports of open subgroups. A partially defined multiplication on intervals allows arbitrarily distant vertices to be recovered from one vertex while bounding the part of the graph visible to any fixed number of generators.

\section{Classification of outer automorphism groups}

Let $G$ be a closed permutation group on a countably infinite set, with the topology of pointwise convergence. It is \emph{oligomorphic} if it has finitely many orbits on $n$-tuples for every $n$. We take continuous automorphisms throughout. We give $\Aut(G)$ the topology of pointwise convergence on the cosets of open subgroups and $\Out(G)=\Aut(G)/\Inn(G)$ the quotient topology. For oligomorphic $G$ the first group is Polish and $\Inn(G)$ is closed \cite{np,ns}. Nies and Paolini proved that $\Out(G)$ is totally disconnected and locally compact \cite[Theorem 1.1]{np}. They asked whether it must even be profinite.

An older question concerns comparing two groups. Kechris, Nies and Tent \cite[p.~2]{knt} asked whether topological isomorphism of oligomorphic groups admits a lower bound strictly above equality of reals. Nies, Schlicht and Tent \cite[Theorem 4.3]{nst} obtained an upper bound by a countable Borel equivalence relation. Both the smoothness question and the profiniteness question appear in the 2025 problem list \cite[Problems 19 and 21]{list25} and in Paolini's discussion \cite[p.~3102]{owr}. Nies singled out the finite language case in 2026 \cite[Problem 2.1]{list26}, asking whether the countable group $\Out(\Aut(M))$ is then always finite.

The two upper bounds are sharp. In fact the second remains sharp when the invariant in the first is held constant.

\begin{theorem}\label{th:out}
A Hausdorff topological group $H$ occurs as $\Out(G)$ for an oligomorphic $G$ if and only if it is totally disconnected, locally compact and second countable. It occurs with $G=\Aut(M)$ for a countably infinite $\omega$-categorical structure in a finite language if and only if $H$ is countable discrete. In the latter case $M$ can be a simple graph.
\end{theorem}

Recall that $R\leqb S$ means that some Borel map takes pairs related by $R$ to pairs related by $S$ and unrelated pairs to unrelated pairs. Borel bireducibility means reducibility in both directions. A smooth relation is one reducible to equality on the reals. Let $E_\infty$ be the orbit relation of the left shift of the free group $\fr$ on $2^{\fr}$, universal among countable Borel equivalence relations \cite{djk}. We use the usual Effros Borel space of closed subgroups of $\Sym(\bbN)$, restricted to the Borel set of oligomorphic groups.

\begin{theorem}\label{th:iso}
Topological isomorphism of oligomorphic groups is Borel bireducible with $E_\infty$. More precisely, fix any totally disconnected locally compact second countable group $H$. There is a Borel assignment $x\mapsto G_x$ of closed oligomorphic groups such that
\[
   \Out(G_x)\cong H,\qquad
   G_x\cong G_y\ \Longleftrightarrow\ x\,E_\infty\,y .
\]
All groups $G_x$ are centerless and $G$-finite. When $H$ is countable discrete, $G_x$ can be taken to be the automorphism group of a simple $\omega$-categorical graph $M_x$ depending Borelly on $x$. In particular, bi-interpretability without parameters of countably infinite $\omega$-categorical graphs, or of their complete theories, is Borel bireducible with $E_\infty$.
\end{theorem}

All groups are Hausdorff and group isomorphisms in the statements are topological. The assertion with fixed $H$ specifies the range of a Borel reduction and requires no Borel hypothesis on the full class with that outer group. Taking $H=1$ gives groups for which every continuous automorphism is inner.

Recall that $G$-finiteness means that each open subgroup has a least open subgroup of finite index in it. Nies and Paolini \cite[Theorem 1.2 and pp.~3--4]{np} proved smoothness for groups with finitely many essential subgroups up to conjugacy, and suggested $G$-finiteness as a possible dividing line. In Section~\ref{sec:essential} we compute the essential subgroups of our examples. Each vertex of an auxiliary graph contributes exactly two conjugacy classes. Thus there can be infinitely many even under $G$-finiteness. The distinction between oligomorphic groups and other groups with prescribed outer group matters here. For example, the recent countable realization theorem of Bruce and Takeishi \cite{bt} concerns abstract automorphisms of finitely generated topological full groups. The groups needed here must admit a closed action with finitely many orbits in every power.

\subsection*{The construction in outline}

Consider a directed graph with finitely many colors, finite out-degree and a path from any vertex to any other. At each vertex place a sort of intervals. Two abutting intervals at one vertex may be multiplied to give their union at an out-neighbor. The product includes a new label, so different products over the same endpoints need not coincide. Each sort generates all the others. Yet a term over $n$ generators can have at most $n$ leaves, since it concatenates nonempty intervals in order. One can therefore forget all but one vertex and still have a closed oligomorphic action. Changing the retained vertex does not change the topological group.

Forgetting the vertex names presents two different problems. To recover the graph from the topological group we first recover all individual intervals from the open subgroups. To present the group in finite language we have to recognize a product whose value lies outside the retained sort. We use incidences with a set of test points for the second task. A family of finite cliques passes the incidence and relation data back across one edge. The same cliques prevent a topological isomorphism from reversing any of these choices. The auxiliary graph is visible without a distinguished vertex. This last fact will allow the change of origin in the shift action.

\section{Intervals at the vertices}\label{sec:age}

We work with a nonempty finite or countable graph $D=(V,(R_i)_{1\le i\le9})$, where $R_i\subseteq V^2$. Loops are allowed, and two vertices can be related in several colors. Assume the graph is strongly connected, has finite out-degree, and every vertex has an incoming edge. Isomorphisms preserve each color. Call $D$ \emph{deterministic} if each $R_i$ is the graph of a partial function. We shall construct a topological group $G(D)$ with the following properties.
\begin{theorem}\label{th:machine}
The group $G(D)$ has a closed oligomorphic action, and
\[
 G(D)\cong G(D')\ \Longleftrightarrow\ D\cong D',
 \qquad
 \Out(G(D))\cong\Aut(D).
\]
The group on the right carries pointwise convergence. If $D$ is deterministic, one fixed finite relational language of arity at most three suffices for a structure with automorphism group $G(D)$.
\end{theorem}

\subsection{Finite structures and closed embeddings}
The sorts are an ordered set $X$, an unordered set $T$ of test points and one sort $S_v$ of arcs for each $v\in V$. An individual finite structure may have empty sorts. The vertex names are external indices. No vertex of $D$ is an element of a sort. The data are as follows.

\begin{enumerate}
\item The set $X$ is linearly ordered. Each arc $a$ has three projections in $X$, its tag, left endpoint and right endpoint, with
\[
             \tau a<\ell a<r a .
\]
Different arcs may have the same three projections.
\item An irreflexive symmetric graph $E$ on arcs has edges only within a single sort, and contains no clique of size ten. There is a relation $P(a,t)$ on arcs and test points.
\item There is one partial binary operation $F$ on arcs. A defined product $F(a,b)=z$ has one color $i$. Write $D_i(a,b)$ for this event with the value left unspecified. We require
\[
\begin{gathered}
 a,b\in S_v,\quad r a=\ell b,\quad z\in S_w,\quad R_i(v,w),\\
                   \ell z=\ell a,\qquad r z=r b .
\end{gathered}
\]
The tag of $z$ need only satisfy its own strict inequality. Even at matching endpoints the operation may be undefined. We use the derived relation
\[
 Q(a,b,t)\ \Longleftrightarrow\ F(a,b)\text{ is defined and }P(F(a,b),t).
\]
\end{enumerate}

A closed subset contains the projections of its arcs and every defined product of its arcs. We use induced structures on closed subsets and embeddings onto these, so that undefined products stay undefined. We write $\cl(A)$ for the least closed set containing $A$.

\subsection{Clique constraints on finite structures}\label{sec:marks}
We now specify the remaining restrictions on finite structures. They use cliques large enough to carry a label and small enough to occur in our graph. Take an $E$-clique of nine arcs with distinct tags, listed as $a_1,\ldots,a_9$ in increasing tag order. If $\ell a_6,\ldots,\ell a_9$ are distinct, their relative ranks, in that order, form a permutation of $1,2,3,4$. Assign the first thirteen permutations in lexicographic order, one each and in order, to
\[
       \tau,\ E,\ D_1,\ldots,D_9,\ P,\ Q .
\]
Ties in the tags, ties among these four left endpoints and unused permutations give no condition. Put
\[
                 z=F(a_1,a_2),\qquad z'=F(a_3,a_4).
\]
We impose the indicated line only when its displayed outputs exist. In the last two lines the implication holds for each $t\in T$.
\[
\begin{array}{c|l}
\text{label}&\text{requirement}\\ \hline
\tau & \tau z=\ell a_5\\
E & E(z,z')\\
D_i & D_i(z,z')\\
P & \bigwedge_{j=1}^9P(a_j,t)\ \Longrightarrow\ P(z,t)\\
Q & \bigwedge_{j=1}^9P(a_j,t)\ \Longrightarrow\ Q(z,z',t)
\end{array}                                                    \tag{1}
\]
For example, at a clique with label $D_i$ and both outputs present the product $F(z,z')$ must be defined in color $i$. This forces matching endpoints as well. At a clique with label $P$, only $z$ is needed. Crucially, a clique has at most one reading. Its order is fixed before we ask which products are defined.

\begin{lemma}\label{lem:free}
The class has strong amalgamation over closed substructures. The order can be any common extension of the two orders. Closure of a set of size $n$ is finite with a bound depending only on $n$.
\end{lemma}
\begin{proof}
Over the common closed substructure take a disjoint union of the complements. Choose the order as stated, take unions of the old data and put no new edges, incidences or products across the two sides. This is consistent even for a product on the intersection, since its value and color already lie in the common data. Every clique of size at least two lies on one side. All products of its arcs remain there, so the first three lines of (1) hold. A test point exclusively on the other side can see all nine arcs only if all nine are shared. In that case all needed products are shared too and the test is already enforced on the side containing the test point. This proves the remaining lines.

The leaves of a defined arc term read from left to right give consecutive intervals of strictly positive length in the order sense. Their left endpoints strictly increase. Thus a generating arc occurs at most once. There are at most
\[
                  B_n=\sum_{j=1}^n\frac{n!}{(n-j)!}\,C_{j-1}
\]
possible arc terms, where $C_k$ is the $k$th Catalan number, counting the parenthesizations. Projections never produce an arc. A bound for the whole closure is $n+4B_n$.
\end{proof}

We call the amalgams just described free over their base, leaving the order interleaving to be specified when needed. There are countably many finite structures up to isomorphism. The empty structure is allowed and the conditions pass to closed subsets. We obtain a countable limit $U_D$, universal for this class and homogeneous on finite closed sets. To see directly which extension property is in use, successively amalgamate every finite closed extension over every embedding of its base that has appeared, scheduling them in a countable fair order. The resulting union realizes each such extension. A back-and-forth, closing after adjoining each new point by Lemma~\ref{lem:free}, proves homogeneity and uniqueness. Every sort is infinite, and $X$ is a dense linear order without endpoints. Write $G(D)$ for the full automorphism group preserving all the named sorts and data.

\subsection{Recovery of the input sort from a single edge}\label{sec:read}
We need the converse to the requirements in (1), in a strong form that gives control of the input sort.

\begin{lemma}\label{lem:witness}
Fix an edge $R_k(v,w)$. Every arc in $S_w$ is $F(a,b)$ for some $a,b\in S_v$ in color $k$. Each true instance of the right side of (1) on $S_w$ has a witnessing clique in $S_v$ of the indicated label, with the indicated outputs. Here an instance of the tag line specifies the value $\ell a_5$, and for $P,Q$ the prescribed $t$ sees all nine inputs. All required input products giving the outputs may be taken in color $k$.
\end{lemma}
\begin{proof}
Start with a finite closed set containing the parameters. To produce a given $z$, insert a fresh point strictly between $\ell z$ and $r z$. Use the two subintervals as supports of two fresh arcs in $S_v$, giving them tags to the left of the intervals. Declare their product to be $z$ in color $k$. For the assertion about one product these two arcs may be isolated in $E$.

For a prescribed instance of (1), use this construction for $a_1,a_2$ and, when needed, for $a_3,a_4$ with output $z'$. Supply the other arcs with arbitrary nonempty intervals, respecting the specified left endpoint of $a_5$ for the tag line and the desired ranks for $a_6,\ldots,a_9$. Choose all nine tags in increasing order to the left of all the endpoints. This is legitimate even when the input and output sorts coincide. Make the nine arcs a clique, with no other new $E$-edges. Give them incidences precisely with the prescribed $t$ for the last two lines, and none otherwise. Leave all other products involving new arcs undefined.

The new clique is the only new clique of size nine. It imposes just the chosen line, satisfied by the given data. In particular for the $D_i$ line the old closed set already contains $F(z,z')$. No old clique has acquired a new test point. The finite extension embeds over the parameters into $U_D$.
\end{proof}

\begin{lemma}\label{lem:sep}
The map $a\mapsto N(a)=\{t\in T:P(a,t)\}$ is injective on the union of all arc sorts.
\end{lemma}
\begin{proof}
Close two distinct arcs and adjoin a fresh test point incident with just one of them and with no other arc of that closure. It sees no entire clique of size nine, so (1) holds.
\end{proof}

\section{A closed action with one arc sort}\label{sec:root}

\begin{proposition}\label{prop:action}
For every $o\in V$ restriction to $M_o=X\cup T\cup S_o$ is a topological isomorphism of $G(D)$ onto a closed oligomorphic permutation group.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:witness}, along any directed path from $o$ every arc at the end is an arc term in $S_o$. Thus $M_o$ generates $U_D$. Evaluation of a term uses only finitely many points, so restriction is injective and its inverse on the image is continuous. Suppose a sequence of restrictions converges to a permutation $h$. Its inverses converge to $h^{-1}$. On any element given by a term, the images in the full action eventually stabilize, and two expressions for the same element have the same eventual image. The limits obtained from the two sequences are mutually inverse and preserve all data, including undefinedness of products. This proves closedness.

The closure of an $n$-tuple in $M_o$ uses only arc sorts reachable from $o$ in at most $n$ steps, a finite list by finite out-degree. Its size is bounded by Lemma~\ref{lem:free}. Hence there are finitely many isomorphism types of these finite structures with the tuple named. Two tuples of the same type are in the same orbit by homogeneity.
\end{proof}

The proof explains why the distance into the graph is controlled by tuple length even for a graph with short cycles. Repeated traversal requires new leaves. A unary operation taking a generator to the next sort would immediately destroy this control on an infinite directed ray.

\begin{proposition}\label{prop:finite}
For deterministic $D$, the following data on $M_o$ have exactly the group of Proposition~\ref{prop:action} as automorphisms.
\[
     X,T,S_o,\quad <,\quad \tau,\ell,r,\quad E,P,D_1,\ldots,D_9,Q .
\]
Use binary graphs for the projections and restrict every relation to $M_o$. In particular, $Q(a,b,t)$ records a test of the product even when the product lies outside $M_o$.
\end{proposition}
\begin{proof}
One inclusion is immediate. Let $h$ preserve the listed data. For $m\ge0$ let $L_m$ consist of $X,T$ and the arc sorts reachable within $m$ steps of $o$. Suppose $h$ has been extended to a sort-preserving permutation of $L_m$ preserving all the listed data there, with the arc sort predicates understood separately. Each arc $z$ in $L_{m+1}\setminus L_m$ has an expression $z=F(a,b)$ from $L_m$. Define its image by
\[
                    h^+z= F(ha,hb).
\]
The color is preserved by $D_i$, and determinism puts the new product in the required sort. For any defined product on $L_m$, preservation of $Q$ gives
\[
                N(F(ha,hb))=h[N(F(a,b))].
\]
This identity and Lemma~\ref{lem:sep} prove independence of the expression, compatibility with $h$ on old outputs, and preservation of $P$. Applying the construction to $h^{-1}$ proves bijectivity. Left and right endpoints are inherited from the inputs.

For a newly reached sort $S_w$, choose a single edge to it from a sort in $L_m$. For any tag or true instance of $E,D_i,P,Q$ on $S_w$, take the witnessing clique of Lemma~\ref{lem:witness} along that edge. All nine inputs are in $L_m$. Their images still form a clique of the same label, whose required products are the images of the specified outputs. For the test lines the image test point still sees the entire clique. Thus (1) gives each indicated relation on the images, including the tag equality. The inverse gives reflection. Relations $E,D_i,Q$ involving two different arc sorts are always false. This proves the induction, including the case of two expressions arriving from different predecessors. The union preserves every defined product by construction and reflects its domain by the colors. It is the desired lift.
\end{proof}

For clarity, $G(D)$ on the full union may have infinitely many orbits on singletons. All assertions of oligomorphy refer to the action of Proposition~\ref{prop:action}. We work on the full union to analyze the topology, which that proposition allows us to do without changing the group.

\section{Finite supports intrinsic to the group}\label{sec:supp}

Write $U=U_D$ and $G=G(D)$. Use $G_A$ and $G_{\{A\}}$ for the pointwise and setwise stabilizers of a finite closed set $A$. If $u\notin A$, the orbit $G_Au$ is infinite. Indeed, take arbitrarily many free copies of $\cl(A\cup\{u\})$ over $A$ and use homogeneity. In particular the set of points with finite $G_A$-orbit in $U$ is precisely $A$.

The order is the one obstacle to a literal free amalgamation argument for open subgroups. We give the required movement argument explicitly.

\begin{lemma}\label{lem:intersection}
For finite closed $A,B$ and $C=A\cap B$,
\[
                     \overline{\langle G_A,G_B\rangle}=G_C .
\]
\end{lemma}
\begin{proof}
Put $K=\cl(A\cup B)$. We show that any two copies over $C$ of a finite closed structure $Y$ containing $C$ are related, as enumerated copies, by the generated subgroup. We first move either copy to be free from $K$ over $C$ up to the order. Use $Y$ also for its successive images.

Amalgamate $\cl(Y\cup A)$ freely with $K$ over $A$. Realize this over $K$ and use homogeneity over $A$ to move the first structure there. Now $Y\cap B=C$. Next amalgamate $\cl(Y\cup B)$ freely with $K$ over $B$, moving by $G_B$. Now $Y\cap K=C$. Moreover $Y$ and $A$ together form a free amalgam over $C$ apart from their order. Indeed $Y\setminus C$ lies outside $K$ and $A\setminus C$ lies outside the new copy of $\cl(Y\cup B)$. Mixed pairs have no edges, incidences or products. Projections and pairs involving the shared points stay in the corresponding closed sets.

Take a fresh free amalgam of $Y$ with $K$ over $C$, keeping the order of $Y$ relative to $A$. Such an interleaving exists since the orders agree on $A$ in $Y\cup A$ and $K$. The agreement of all other data on $Y\cup A$ just proved lets us move to this copy by $G_A$.

It remains to arrange a common order relative to $K$. In each gap determined by $C\cap X$, including the two unbounded gaps, move the points of $(Y\setminus C)\cap X$ to the left of all the points of $(K\setminus C)\cap X$, preserving both internal orders. One adjacent interchange at a time suffices. At a crossing with a point of $A\setminus C$ the order relative to $B$ is unchanged, so realize the new free copy over $K$ and move by $G_B$. At a crossing with a point of $B\setminus C$ move by $G_A$. A point belonging to neither may be crossed using either subgroup. All these moves are possible by homogeneity since the relevant unions are closed and free apart from the specified order. The resulting two enumerated copies agree in type over $K$, hence are related by $G_K$. This proves the claim about copies. Applying it to closures of arbitrary finite sets together with $C$ gives density in $G_C$. The reverse containment follows from closedness.
\end{proof}

\begin{proposition}\label{prop:support}
Every open $W\le G$ has a unique finite closed support $A$ satisfying
\[
                      G_A\le W\le G_{\{A\}} .
\]
If $W,Z$ have supports $A,B$, respectively, then
\[
              A\subseteq B\quad\Longleftrightarrow\quad
                         [Z:Z\cap W]<\infty.                       \tag{2}
\]
\end{proposition}
\begin{proof}
Some finite closed $A$ has $G_A\le W$. Choose one of least size. As $W$ is closed, Lemma~\ref{lem:intersection} makes $A$ a subset of every such choice. Each $g\in W$ carries $A$ to another choice of the same size. Thus $gA=A$. The set of points with finite $W$-orbit is exactly $A$, proving uniqueness.

If $A\subseteq B$, then $G_B\le Z\cap W$ and $[Z:G_B]<\infty$. Conversely finite index implies that each point of $A$, having finite orbit under $Z\cap W$, has finite orbit under $Z$. Thus it lies in $B$.
\end{proof}

Open subgroups commensurable in both directions therefore code one finite closed set. With the order (2) their classes form the entire lattice of finite closed sets with intersection as meet and closure of union as join. This description uses only the topological group and is equivariant for conjugation.

\begin{lemma}\label{lem:points}
A topological isomorphism $\alpha:G(D)\to G(D')$ is induced by a bijection $h:U_D\to U_{D'}$ carrying finite closed sets to the corresponding finite closed sets. It takes $X$ onto $X'$, $T$ onto $T'$, and $S_v$ onto $S'_{\pi v}$ for a bijection $\pi$ of vertices.
\end{lemma}
\begin{proof}
In the recovered lattice, the nonzero join-irreducible elements are exactly the closures of singletons. Indeed every finite closed set is the join of those it contains. A point of $X$ or $T$ gives an atom. An arc $a$ gives the four-element set $\{a,\tau a,\ell a,r a\}$, all of whose proper closed subsets are contained in the three projections. These closures are distinct for distinct points. The atoms lying below a non-atomic join-irreducible are precisely the points of $X$, since every ordered point occurs as a projection, by a one-arc extension. The other atoms recover $T$.

Membership of a point in a closed set means containment of its singleton closure. We thus obtain $h$ on all points and its indicated action on sets. Conjugation on the lattice gives $h(gu)=\alpha(g)h(u)$ for every $g,u$. The orbits on arcs are exactly the individual $S_v$, by homogeneity on one-arc closures. This gives $\pi$.
\end{proof}

In particular the groups are centerless, since any central element acts trivially by conjugation and therefore fixes all the recovered points.

\section{Recovering the operations and all the colors}\label{sec:decode}

Retain $h,\pi$ of Lemma~\ref{lem:points}. The information so far includes the unordered triple of projections of each arc. We will show that $h$ preserves all the data, allowing the renaming $\pi$ of sorts.

\subsection{Orientation and products}
There are exactly two orbits on distinct ordered pairs in $X$, since finite sets of ordered points alone are closed. Thus $h$ is increasing or decreasing there. The join of two different arc closures has a third arc precisely when the two arcs have a defined product in some order. Indeed a term using them both must use each just once, and the product interval strictly contains both intervals. This also recovers the output as the unique third arc.

If the order were reversed, a triple would change roles according to
\[
       \tau'(ha)=h(r a),\quad \ell'(ha)=h(\ell a),\quad r'(ha)=h(\tau a).
\]
Take a defined product of two arcs with both tags strictly to the left of both left endpoints. This configuration exists by splitting an interval along any edge, as in Lemma~\ref{lem:witness}. Neither image right endpoint would match the other left endpoint, contradicting the presence of a third arc in the join. Consequently $h$ is increasing. It preserves every projection in its role. For a defined product the matching endpoints now determine its orientation. We have recovered $F$, including undefinedness, without using the colors.

\subsection{Edges of the clique graph}
Say that $a$ is to the far left of $b$ if $r a<\tau b$. Among such ordered pairs in one fixed arc sort there are exactly two orbits, distinguished by $E$. The two-arc closures have no products and the order of their six projections is fixed. Both choices of edge are allowed. An isomorphism cannot exchange the two orbits, since there are ten independent arcs with each to the far left of the next, whereas a clique of size ten is forbidden. This recovers $E$ on separated pairs in each sort.

For arbitrary distinct $a,b$ in one sort we claim that $\neg E(a,b)$ holds precisely when there are eight arcs in that sort, pairwise separated and to the far left of both $a,b$, forming a clique and adjacent to both. The existence of the eight implies the nonedge by the forbidden ten-clique. For the converse, close $a,b$ and adjoin eight fresh arcs as described. Give them no edges to any other old arc and no new incidences or products. A new nine-clique must consist of the eight with one of $a,b$, since $a,b$ are nonadjacent. Every pair in that clique is separated and hence its first required product is undefined. Thus (1) holds. All comparisons on the right of the criterion have already been recovered. This proves preservation of $E$ everywhere.

\subsection{Incidences with the test points}
For any $v$, there are exactly two orbits on $S_v\times T$, since an arc, its projections and one test point carry just the bit $P(a,t)$. Write $\epsilon_v\in\{0,1\}$ for the possible change of this bit under $h$, using addition modulo two. Suppose $\epsilon_v=1$ and choose an outgoing edge from $v$ to $w$. Form a nine-clique of label $P$ in $S_v$ with $z=F(a_1,a_2)\in S_w$ outside the clique. Take one test point $t$ seeing none of its nine members and set
\[
                          P(z,t)=\epsilon_w
\]
as a bit. This is a permitted finite configuration. Use a split interval for the first pair, isolated $z$ in the clique graph, no other products, and the prescribed ranks and tags. The antecedent of the test is false. This works also for $w=v$.

The image clique has the same label because we know the projections, order and $E$. Its image test point sees all nine inputs but misses the output. This contradicts (1). Hence every $\epsilon_v$ is zero. Preservation of $Q$ follows from that of $F$ and $P$.

\subsection{Product colors and the quotient topology}
For $D_i(a,b)$ true in $S_w$, choose any incoming edge to $w$. Lemma~\ref{lem:witness} gives a clique of label $D_i$ with outputs $a,b$. Its image has the same label and corresponding outputs. By (1) the image product has color $i$. Apply the same argument to $h^{-1}$. Finally,
\[
 R_i(v,w)\quad\Longleftrightarrow\quad
 \exists a,b\in S_v\ \big(D_i(a,b)\ \text{and}\ F(a,b)\in S_w\big).
\]
The forward direction uses the first assertion of Lemma~\ref{lem:witness}. Thus $\pi$ is a colored graph isomorphism.

Conversely, any isomorphism of the colored graphs relabels the finite structures in both directions. By uniqueness of the limit it lifts to a bijection of the full structures respecting that relabeling. Conjugation by the lift gives a topological group isomorphism. For $D=D'$ this supplies the surjectivity of the natural homomorphism
\[
                  \rho:\Aut(G(D))\longrightarrow\Aut(D).
\]
Composition is respected since the action on the lattice is functorial. Its kernel consists exactly of inner automorphisms. Indeed an automorphism fixing the vertices has an implementing bijection preserving every sort and all the data, hence belonging to $G(D)$. Conversely each element of $G(D)$ fixes the sort names.

For each vertex $v$, choose an arc $a$ in $S_v$. The stabilizer in $\Aut(G(D))$ of the open subgroup $G_{\cl(\{a\})}$ is open in the coset topology. It fixes the corresponding lattice element and so fixes $v$. This proves continuity of $\rho$. The target is a closed permutation group on a countable set, hence Polish. The open mapping theorem for Polish groups identifies the quotient topology with its given topology. This completes Theorem~\ref{th:machine}.

\section{The essential open subgroups}\label{sec:essential}

Use the definitions of \cite[Definitions 5.10--5.11]{np}. An open subgroup is irreducible if it has no proper open subgroup of finite index. An irreducible subgroup is almost essential if finite intersections of its conjugates form a neighborhood basis at the identity. Its depth is the minimum length of a maximal chain from it up to the whole group. The essential subgroups are the almost essential ones of least depth. Here every interval above an open subgroup is finite by Proposition~\ref{prop:support}, since supports can only shrink and the options on a given support are finite.

\begin{proposition}\label{prop:essential}
Each $G(D)$ is $G$-finite. Its essential subgroups are exactly the pointwise stabilizers of one arc and one test point. They have depth five, and there are exactly two conjugacy classes for each $v\in V$.
\end{proposition}
\begin{proof}
For an open $W$ of support $A$, every open subgroup of finite index in $W$ has the same support by (2), and contains $G_A$. Thus $G_A$ is the least such subgroup, proving $G$-finiteness. The irreducible open subgroups are precisely the $G_A$.

The pointwise stabilizer $G_A$ is almost essential exactly when $A$ contains both an arc and a test point. Indeed the support of an intersection of finitely many conjugates is the closure of the union of the translates, since pointwise stabilization of a set fixes its closure. If $A$ contains no arcs, these closures contain no arcs. The same holds for test points. In either case (2) precludes a neighborhood basis. Conversely the translates of one arc cover its entire sort and the translates of one test point cover $T$. All arc sorts are then generated along directed paths, and every point of $X$ occurs as a projection. Each point is obtained from finitely many translates.

We check the depth, allowing intermediate groups which need not be pointwise stabilizers. For a covering pair $W<Z$ write $A,B$ for their supports, so $B\subseteq A$. If $B\subsetneq A$, there can be no $W$-invariant closed $C$ strictly between $B$ and $A$. Otherwise $W G_C$ is a subgroup, since $W$ normalizes $G_C$. It is between $W$ and $Z$ and has support $C$ by Proposition~\ref{prop:support}. Every point of $A\cap X$ is fixed by $W$, by the finite linear order. Thus a step losing such a point $p$ can lose only $p$, by taking $C=B\cup\{p\}$. A step losing test points cannot also lose arcs, by taking $C=B\cup(A\cap T)$. A support containing an arc and a test point has at least three ordered points, so any maximal chain to the top has length at least five.

For the support of a single arc and a test point one may drop the arc, the test point, then the three ordered points one at a time. All the supports in this chain are rigid and consecutive ones differ by one point. Proposition~\ref{prop:support} shows there is no intervening group, so depth five is attained.

In a chain attaining five from an almost essential subgroup, each step must strictly shrink support. Starting at a pointwise stabilizer, every such covering step ends at a pointwise stabilizer, since $G_A<G_B\le Z$ when $W=G_A$ and $B\subsetneq A$. A step losing multiple test points can now be refined by adding just one to $B$. A step losing multiple arcs can be refined by adding a missing arc of greatest interval length, measured by the number of points of $A\cap X$ in its interval. Indeed all projections are retained and any new product involving that arc has strictly greater length, so is in $B$. Thus every step loses just one point. The support has size five and is as claimed. Conjugacy is determined by the orbit of the arc and test point, giving the two choices of the incidence bit for each vertex.
\end{proof}

\section{Prescribing the outer group}\label{sec:groups}

\subsection{Graphs for locally compact groups}
We use only the first four colors here. Let $H$ be a totally disconnected locally compact second countable Hausdorff group. We construct a graph $D_H$ satisfying the hypotheses of Section~\ref{sec:age} with $\Aut(D_H)\cong H$.

Choose a countable identity neighborhood basis of compact open subgroups $U_n$ by van Dantzig's theorem. On
\[
                        Y=\coprod_{n\in\bbN}H/U_n
\]
left translation gives a faithful action on a countable set. Indeed second countability makes the disjoint family of open cosets at each level countable, and the subgroups separate the identity. The stabilizers are compact open and the action induces the topology of $H$. Its image is closed. For a convergent sequence of permutations in the image, the eventual value at one point places a tail of its lifts in a fixed coset of a compact stabilizer. A convergent subsequence of that tail realizes the given permutation.

List all $H$-orbits $O_i$ on nonempty finite tuples from $Y$, with arities $d_i$. For each $i,j$ with $1\le j\le d_i$ choose a distinct natural number $m(i,j)$. The fiber over a fixed $j$th coordinate in $O_i$ is finite, being empty or one orbit of the compact stabilizer of that coordinate on a discrete tuple space.

Put a ray $(y,n)$, $n\ge0$, over each $y\in Y$, with color one edges up and color two edges down. Add a vertex $[u]$ for each tuple $u\in O_i$. Insert edges
\[
     [u]\ \xrightarrow{\ 3\ }\ (u_j,m(i,j)),
     \qquad (u_j,m(i,j))\ \xrightarrow{\ 4\ }\ [u]
                  \qquad(1\le j\le d_i).
\]
The fiber observation gives finite out-degree on the rays. Pair tuples connect all the rays in both directions. Every vertex has an incoming edge.

The rays are recognized by outgoing color one edges, and their levels by distance from the initial vertex along that color. The outgoing color three neighbors of $[u]$ record $i$ and the whole ordered tuple $u$, including repetitions. Thus graph automorphisms are precisely permutations of $Y$ preserving all the orbits on finite tuples, acting also on their tuple vertices. Such a permutation agrees on each finite set with an element of $H$, so belongs to $H$ by closedness. This correspondence is a homeomorphism, since restriction to level zero and extension by the action on finite tuples are continuous.

If $H$ is countable discrete we instead choose a deterministic $D_H$. Take the same rays indexed by $y\in H$ and a sequence $(h_n)$ listing all elements, allowing repetitions. At level $n$ add the edges
\[
                        (y,n)\ \xrightarrow{\ 3\ }\ (yh_n,n).
\]
These connect the rays strongly. A permutation of rays preserving the edges commutes with every right translation, hence is left translation by the image of the identity. Fixing the initial point on the identity ray fixes everything, so the resulting group is discrete. This includes finite $H$ and the trivial group.

For instance take $H=\mathbb Z$. The translation taking the identity ray to the next ray lifts to an automorphism of the topological group. Its powers move the conjugacy class of a single arc stabilizer through pairwise distinct classes. At the same time the lifts of all graph automorphisms fixing the identity ray are inner. This gives a finite language example with infinite cyclic outer group and exhibits where a permutation of the forgotten vertices enters the group topology.

\subsection{The finite language upper bound}
For completeness, let $G=\Aut(M)$ with $M$ countably infinite and $\omega$-categorical in finite language. Replace functions and constants by their graphs and singleton predicates. Let $N$ be the normalizer of $G$ in the symmetric group on the domain. The $N$-orbit of the finite list of basic relations is finite. Each image is $G$-invariant, hence a union of some of the finitely many tuple orbits of the relevant arity. The stabilizer of the list is $G$, so $[N:G]$ is finite.

Choose representatives $u_j$ of the finitely many point orbits. The subgroup of $\Aut(G)$ fixing each open subgroup $G_{u_j}$ is open. Each automorphism $\beta$ in it is implemented on the domain by
\[
                            gu_j\longmapsto\beta(g)u_j .
\]
Fixing the stabilizers gives well-definedness and bijectivity, and the displayed permutation normalizes $G$. Thus the image of $N$ under conjugation is open and contains $\Inn(G)$ with finite index over it. The quotient $\Out(G)$ has a finite open subgroup. It is Hausdorff and second countable by \cite{np}, hence discrete and countable.

\subsection{Realization by a single undirected graph}\label{sec:one}
We record the reduction of the fixed finite relational language to a single graph, also for use with Borel parameters. Start with a vertex for each element and one vertex for each tuple in each relation, labeled by the relation. For each such tuple introduce a separate vertex for each position, labeled by the relation and position, adjacent to the tuple vertex and to the element in that position. Repeated entries cause no ambiguity. All labels, including the element label, lie in a fixed finite list numbered by positive integers.

To each vertex of label $j$ attach four disjoint pendant paths of lengths $1,2,3,3+j$. Forget the labels. The original vertices are exactly those of degree at least four. Removing them reveals the four path lengths at each, and therefore recovers its label. The lengths are distinct, so a label-preserving permutation of the original incidence graph has a unique extension. Every automorphism is determined by the permutation of the element vertices, and these are precisely the automorphisms of the given structure. Both restriction and extension are continuous since each added vertex is specified by finitely many elements and its finite label, position or path data.

If the original group is oligomorphic, so is this graph action. An $n$-tuple is coded using boundedly many original elements and finitely many choices of the extra data. By the Ryll-Nardzewski theorem the graph is $\omega$-categorical. This construction is Borel on countable structures by using the increasing enumeration of the realized vertex codes in a fixed countable list.

The unrestricted upper bound in Theorem~\ref{th:out} is \cite[Theorem 1.1]{np}. The two constructions of $D_H$, Theorem~\ref{th:machine}, the finite language upper bound and the preceding graph coding prove both assertions of Theorem~\ref{th:out}.

\section{The full lower bound at a fixed outer group}\label{sec:borel}

There is a useful distinction between putting bits on the Cayley graph of a group and putting a mark on each point of an actual shift orbit. The first construction may retain the stabilizer of the bit sequence. In the second, reading the marks along words distinguishes every pair of vertices, even on periodic orbits.

Let $\fr$ have free generators $a,b$ and use the left action
\[
                       (g\cdot x)(s)=x(g^{-1}s),\qquad x\in 2^{\fr}.
\]
For each $x$ form a graph $C_x$ on the actual orbit $\fr\cdot x$. Put directed edges from $y$ to $a\cdot y,a^{-1}\cdot y,b\cdot y,b^{-1}\cdot y$ in colors five through eight, respectively. Put a loop of color nine at $y$ if and only if $y(1)=1$.

\begin{lemma}\label{lem:shift}
The graph $C_x$ is rigid, and $C_x\cong C_{x'}$ if and only if $x\,E_\infty\,x'$.
\end{lemma}
\begin{proof}
Every isomorphism commutes with the four generator actions and preserves the mark. For any $s\in\fr$, the mark at $s^{-1}\cdot y$ is $y(s)$. Hence the image of $y$ agrees with $y$ at every coordinate. The two orbits must be equal and the isomorphism the identity on their common set. Equal orbits give identical graphs.
\end{proof}

Fix $H$ and use $D_H$ of Section~\ref{sec:groups}, choosing the deterministic version in the discrete case. On $V(D_H)\times V(C_x)$ form $D(x)$ with colors one through four acting in the first coordinate only and the others in the second only. This graph is strongly connected, has finite out-degree and incoming edges, and is deterministic when both factors are. Its components for the first color block are exactly the fibers of the second coordinate, and conversely for the second block. This includes singleton components. Every isomorphism between two such products thus induces a bijection of the first coordinate sets and one of the second coordinate sets. Each vertex is the unique intersection of its two fibers, so the isomorphism is the product of these bijections. They must be isomorphisms of the factors, and all such pairs work. The same correspondence identifies the automorphism groups topologically by evaluation on fibers. In particular
\[
 \Aut(D(x))\cong H,\qquad
 D(x)\cong D(x')\ \Longleftrightarrow\ x\,E_\infty\,x' .
\]
Use $G_x=G(D(x))$ in the action of Proposition~\ref{prop:action}. Theorem~\ref{th:machine} and Proposition~\ref{prop:essential} give the isomorphism assertions and $G$-finiteness. Centerlessness was shown in Section~\ref{sec:supp}.

\subsection{Borel uniformity}
Here are details ensuring that the construction gives a reduction on the stated spaces. Enumerate $\fr$ starting at the identity. Code each point of the orbit by the least index of a word sending $x$ to it. Equality of two translates is Borel in $x$, so membership of a code, its generator neighbors and its mark are Borel. The vertex and edge sets of $D(x)$ are therefore Borel in $x$ on a fixed countable set of codes. Choose as root a fixed vertex in $D_H$ paired with the identity index. This root is used only for presenting the action.

Enumerate all finite tables for the structures in Section~\ref{sec:age}, using the vertex codes as sort names. Validity of a given table is a Borel test, including membership of each recorded colored edge in $D(x)$ and the finitely many checks in (1). The same holds for a proposed closed embedding. Build the limit on successive finite initial segments of $\bbN$. Enumerate requests consisting of two tables, a closed embedding of the first into the second, and a proposed embedding of the first into the evolving structure by a finite list of natural numbers. Revisit each request infinitely often. When valid and applicable, use the first free amalgam in the enumeration with the old segment fixed and fresh points appended. Otherwise leave the segment unchanged. These are Borel operations. The extension property holds in the union, since each actual finite embedding into the union appears at a finite stage and remains valid. Requests over the empty base ensure unbounded size.

The resulting data, restriction to the root presentation and reindexing by its increasing enumeration are Borel. To test whether the restricted group meets a basic open set of permutations, take the finite list of prescribed images and close the two tuples in the full union. Test whether the specified map extends to an isomorphism of these finite closed structures. This is Borel by finite closure and is equivalent to meeting the open set by homogeneity. As these tests generate the Effros Borel structure, $x\mapsto G_x$ is Borel. In the deterministic case Proposition~\ref{prop:finite} and Section~\ref{sec:one} give a Borel graph presentation. For that action as well, prescribed images on added vertices translate to finite requirements on the original elements by their unique codes.

\subsection{Complexity bounds for the realization problem}
The upper bound $\,{\cong}_{\rm olig}\leqb E_\infty$ is the theorem of Nies, Schlicht and Tent \cite[Theorem 4.3]{nst}. For graphs we use the reconstruction theorem of Ahlbrandt and Ziegler \cite{az}, also attributed to Coquand, which identifies parameter-free bi-interpretability of countably infinite $\omega$-categorical structures with topological isomorphism of their automorphism groups. This already gives the lower bound by our graph family, both for structures and for their complete theories. Taking a complete theory of a countable graph is Borel by induction on formulas.

For the upper bound on theories we include an elementary countability argument. Complete consistent graph theories with only infinite models form a Borel space in the coding by sentences. Having finitely many $n$-variable formulas up to equivalence modulo the theory, for each $n$, is a Borel condition and characterizes $\omega$-categoricity there. An interpretation of one graph in another is given by finite formula data, including the definable domain, equivalence relation and interpreted edge relation. There are countably many choices and each determines the complete theory of the interpreted graph by translation of sentences. Pairs of interpretations with formulas witnessing definable isomorphisms of their composites to the identities can be checked by countably many sentence tests on the two theories. Hence bi-interpretability on these theories is a countable Borel equivalence relation. Taking theories reduces the structure version to this relation by countable categoricity. This proves Theorem~\ref{th:iso}.

\subsection*{A consequence for the choice of a presentation}
For $H=1$ we obtain a Borel family with trivial outer group in which topological isomorphism still has the full complexity $E_\infty$. In a given group every continuous automorphism fixes every conjugacy class of open subgroups. Across the family the unpointed graph is recoverable, but a Borel choice of a single vertex of $C_x$ invariant under change of $x$ in its orbit would give a complete real invariant for $E_\infty$. The impossibility of such a choice separates the two upper bounds even in the case of rigid auxiliary graphs.

\Needspace{10\baselineskip}\section*{Acknowledgment}
I asked for a resolution of a substantial open problem, encouraged work in mathematical logic, and insisted that closely related results be developed in a single paper. Astra, an AI assistant from OpenAI, selected the questions, developed the interval construction and the proofs, checked the literature, prepared the finite tests and wrote the manuscript. The model belonged to the GPT-6 family.

\end{document}